\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Variation of signed spatial volume]{Sharp total variation of the signed volume of initial spatial subarcs}
\begin{abstract}
For an absolutely continuous path in three dimensions
starting at zero let $x$ be its position and let $y$
be the accumulated integral of $x\times dx$. We prove
that the total variation of $x\cdot y$ is at most
$L^3/(3\sqrt3\pi)$, with equality for positive length
only for the one-turn helix up to similarity and
reparametrization. The terminal inequality follows directly
from planar area. For variation we optimize the absolute
terminal value over all continuations and compare two
infinitesimal steps by reflection. An application bounds
determinant sums built by successively adding a step
at either end of a list.
\end{abstract}
\maketitle

\section{An absolute integral with the signed constant}
Let $x:[0,L]\to\R^3$ start at zero and be parametrized
by arclength. Define
\[
       y(t)=\int_0^t x\times x'\,ds,\qquad H(t)=x(t)\cdot y(t).
\]
For a polygon with steps $v_i$, $H(L)$ is the sum
of increasing step determinants since
$y(L)=\sum_{i<j}v_i\times v_j$ and the three terms
per triple have signs $+,-,+$. This signed functional
agrees with sixfold hull volume on positively ordered
convex arcs \cite{Arc}. It need not do so on arbitrary
paths. We use it in connection with the spatial hull
problems of \cite{K}.

\begin{theorem}\label{main}
For every such path of positive length
\[
       \operatorname{Var} H=\int_0^L |y\cdot x'|\,dt
                      \le \frac{L^3}{3\sqrt3\pi}.
\]
Equality holds exactly for one-turn circular helices
of pitch angle $\arcsin(1/\sqrt3)$ up to similarity,
where reflections are allowed and the initial point is at the origin.
\end{theorem}
The formula for the derivative follows from
$x\cdot(x\times x')=0$. Arclength reparametrization
also gives the result for absolutely continuous
traversals. The absolute value is taken after summing
the preceding pair contributions for the current
step. Taking absolute values of individual triple
determinants is a different operation.

\section{The terminal inequality}
Write $B=1/(3\sqrt3\pi)$. For an initial point of
zero and speed at most one we have $|H(L)|\le BL^3$.
Indeed if $r=|x(L)|>0$, project perpendicular to $x(L)$.
The planar projection $P$ is closed. Subtracting the
mean and using Cauchy--Schwarz and periodic Wirtinger
gives
\[
 |H(L)|=r\left|\int\det(P,P')\right|
    \le\frac{r L}{2\pi}\int |P'|^2
    \le\frac{r}{2\pi}(L^2-r^2)\le BL^3 .
\]
Equality forces $r=L/\sqrt3$, unit speed and constant
axial velocity. In the plane equality forces a rotating
first harmonic plus a constant, hence one circle
traversed once at constant speed. These conditions
give exactly the indicated helices, which attain
equality.

\section{Optimizing the remaining time}
Consider the state $(x,y)$ with $h=x\cdot y$, and
remaining time $t$. Put
\[
  V(t,x,y)=\sup\{|H_{\rm final}|:\ \text{paths of
                          speed at most one for }t\}-|h| .
\]
Here continuation means $x'=u$, $y'=x\times u$ with
$|u|\le1$. In local coordinates starting at zero let
the continuation have displacement $z$ and area vector
$w$. Then
\[
         H_{\rm final}=h+y\cdot z+x\cdot w+z\cdot w .
\]
Indeed the final area vector is $y+x\times z+w$.
The pairs $(z,w)$ for duration $t$ are precisely
$(t z_1,t^2 w_1)$ for a fixed compact set of attainable
unit-time pairs. Compactness follows by uniform
subsequence convergence of Lipschitz paths, since the
area integral is continuous there by integration by
parts and the uniform length bound. In particular the
supremum is attained, and $V$ is locally Lipschitz by
the displayed polynomial and the absolute values.
Also $V(t,-x,y)=V(t,x,y)$ by negating the entire
velocity of the continuation.

Write $r=|x|$, $q=|y|$, $p=|x\times y|$, and for the
continuation data let $a=|z|$, $b=|w|$, $c=|z\cdot w|$,
$d=|z\times w|$. We claim
\begin{equation}\label{value}
 V(t,x,y)=\max_{z,w}\left\{
       c+\sqrt{q^2a^2+r^2b^2+2|h|c+2p d}\right\}.
\end{equation}
In fact, reversing the order of the velocities gives
$(z,-w)$ and negating them gives $(-z,w)$. Thus we
may choose the sign of $z\cdot w$ to agree with $h$.
At fixed signed inner product the maximum of
$y\cdot z+x\cdot w$ over common proper rotations is
the sum of the two largest singular values of
$zy^t+wx^t$. To see this, diagonalize by two orthogonal
frames and align the singular axes, adjusting the
unused third axis for orientation. Both extremes have
the same magnitude by the same freedom. The sum of
squared singular values is $q^2a^2+r^2b^2+2h(z\cdot w)$
by the Frobenius norm. Their product is $pd$ by the
induced map on exterior squares. This proves
\eqref{value}, since sign agreement simultaneously
maximizes the constant term in absolute value and
the magnitude of the linear part. When $h>0$ a
maximizing pair in \eqref{value} can always be
oriented to attain a positive terminal value.

\section{Reflection of a decreasing step}
Along a unit-speed trajectory with time variable $s$
write $V_s=V(L-s,x(s),y(s))$. We show almost everywhere
\begin{equation}\label{drift}
                         V_s'\le-|H'(s)|.
\end{equation}
Take a common differentiability point with $s<L$,
write $u=x'(s)$ and $v=y\cdot u$. A segment of duration
$\delta$ at this velocity has new state
\[
                  x_u=x+\delta u,\qquad
                  y_u=y+\delta x\times u ,
       \qquad x_u\cdot y_u=h+\delta v .
\]
It differs from the actual next state by $o(\delta)$.
The continuation principle gives
\[
 V_s\ge |h+\delta v|-|h|+V(L-s-\delta,x_u,y_u).
\]
This proves \eqref{drift} when $h=0$ or $hv\ge0$.

In the remaining case negate $x,u$ if needed to
have $h>0$, $v<0$, using the symmetry of $V$.
Reflect the velocity,
\[
                   u_*=u-2v y/q^2 .
\]
It has the same norm and the new scalar is $h-\delta v$.
Use subscripts $*,u$ for the two next states.
Then
\begin{align*}
 q_*^2-q_u^2&=O(\delta^2),&
 r_*^2-r_u^2&=-4\delta hv/q^2,\\
 p_*^2-p_u^2&=O(\delta^2),&
 h_*-h_u&=-2\delta v .
\end{align*}
The first follows from $y\cdot(x\times y)=0$ and
the third by cancellation in $p^2=r^2q^2-h^2$.
In fact $p_*-p_u=O(\delta^2)$. This is immediate
when $p>0$. If $p=0$, $x$ is parallel to $y$, so
$y_*=y_u$ and the cross products $x_*\times y_*$
and $x_u\times y_u$ differ only to second order.

For the same continuation data in \eqref{value}, the
radicand at the reflected state minus that at the
ordinary state is therefore
\begin{equation}\label{increase}
          -4\delta v(h b^2/q^2+c)+O(\delta^2).
\end{equation}
All remainders are uniform in the continuation data
at this fixed state. Choose maximizing data for the
ordinary next state. Their radicands are bounded away
from zero as $\delta\to0$: otherwise compactness gives
a maximizing pair at the present state with $a=b=0$
since $h>0$ implies $r,q>0$. A straight continuation
already gives positive value $q(L-s)$. Taking square
roots now gives
\[
        V(L-s-\delta,x_*,y_*)\ge
                        V(L-s-\delta,x_u,y_u)-O(\delta^2).
\]
Apply the continuation principle using $u_*$ instead
of $u$. This proves \eqref{drift}. Moreover it gives
strict inequality whenever all maximizing data at the
present state have $b>0$, by compactness, bounded
radicands and the strictly positive linear coefficient
in \eqref{increase}.

\section{Equality}
Integrating \eqref{drift} proves Theorem~\ref{main}'s
inequality since $V_0=BL^3$ by the terminal bound and
$V_L=0$. If equality holds, then
\[
              V_s=BL^3-\int_0^s |H'|
\]
everywhere. Suppose $|H|$ decreases somewhere. The
set of differentiability points considered above with
$H H'<0$ and equality in \eqref{drift} then has positive
measure by absolute continuity. Let $s_0<L$ be its
essential infimum. We have $\int_0^{s_0}|H'|=|H(s_0)|$
since the derivative vanishes almost everywhere on
the zero set. Choose points of that set of decrease
tending to $s_0$. At each there must be maximizing
continuation data with $w=0$ by the strict conclusion
after \eqref{increase}. Passing to the limit gives
such data at $s_0$. By the definition of $V$ and the
rotation calculation we can continue the original
prefix to attain terminal magnitude $BL^3$ with the
remaining part having area vector zero about its start.
But the terminal equality case is a helix. On every
positive length terminal part its area vector has a
nonzero axial component: up to orientation it is
$R^2(\theta-\sin\theta)$ for circle radius $R>0$ and
angular duration $\theta>0$. This is impossible.
Consequently $|H|$ is nondecreasing, and equality
reduces to terminal equality. Conversely the terminal
extremizers necessarily attain the variation bound.

\section{Three positions for a sign}
For a list $v_1,\ldots,v_n$ with positive lengths $l_i$
and sum of lengths $L$, write $D_{ijk}=\det(v_i,v_j,v_k)$.
The theorem implies
\[
      \left|\sum_{i<j<k}\epsilon_k D_{ijk}\right|
                             \le BL^3,\qquad |\epsilon_k|\le1 .
\]
Indeed $H'$ is constant on each step and its integral
there is precisely the sum with that last index.
Reversing the list handles signs $\epsilon_i$.
There is a different and sharper finite argument for
the middle index. Write $C(l)$ for the maximum absolute
unsigned-coefficient sum $|\sum_{i<j<k}D_{ijk}|$ over
directions with those lengths, determined in \cite{Arc}.

\begin{theorem}\label{middle}
For any $|\epsilon_j|\le1$ we have
\[
           \left|\sum_{i<j<k}\epsilon_j D_{ijk}\right|
                           \le C(l).
\]
\end{theorem}
\begin{proof}
Let $D=\sum v_i$ and $x_j=\sum_{i\le j}v_i$.
The sum equals $\sum_j\epsilon_j D\cdot(x_{j-1}\times v_j)$
by grouping at $j$. If $D=0$ it vanishes. Otherwise
project the vertices onto $D^\perp$ to get a closed
polygon $P_0=P_n=0$. We can realize the same radial
distances $|P_j|$ and projected step lengths with
every $\det(P_{j-1},P_j)$ nonnegative in an oriented
basis. Indeed having placed one vertex, the triangle
with the origin and the next vertex is determined
up to reflection, and when the previous radius is zero
one can choose any ray. The final radius is still zero.
Restore the original axial increments. The new list
has the original lengths and displacement, and its
signed sum equals $|D|\sum_j|\det(P_{j-1},P_j)|$,
which bounds the desired magnitude.
\end{proof}

Here is the application to an ordered list generated
by starting with one step and adding one step at a
time at either end. For each triple in final list order
give its determinant sign $+1$ if its last inserted
member entered on the right and $-1$ otherwise. The
sum with these signs is bounded in magnitude by $BL^3$.
Indeed in insertion order $i<j<k$ let $\sigma_j,\sigma_k$
be the two insertion sides, with right positive.
Reordering the triple contributes $\sigma_j$ from
inserting $j$ and no sign from inserting $k$, since
moving the last member to the front crosses two
members. Thus the desired coefficient in insertion
order is $\sigma_j\sigma_k$. Reorient every
inserted vector $v_i$ by $\sigma_i$, with arbitrary
$\sigma_1\in\{-1,1\}$. The coefficient relative to
these new vectors becomes $\sigma_i$, since
$\sigma_i^2=\sigma_j^2=\sigma_k^2=1$. The first-index
inequality above applies. The distinction between
the insertion rule and a middle-index sign is essential.

These bounds do not control arbitrary patterns of
triple signs. The file \texttt{Item20Swept.lean}
checks scalar Gram identities, reflection, comparison
and the terminal cubic estimate. The continuation
argument, equality classification and polygonal
applications are written proofs.

\end{document}